\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.6in,left=0.8in,marginparsep=0.2in,marginparwidth=1.3in]{geometry}
\usepackage{xcolor,microtype,caption,booktabs,tabularx,needspace,enumitem,tikz,fancyvrb}
\DeclareUnicodeCharacter{21A5}{\ensuremath{\underline{\uparrow}}}
\DeclareUnicodeCharacter{1D34}{\ensuremath{^{\mathsf{H}}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
 \makeatletter
\newtheorem*{numthm@}{\numthmname}
\newenvironment{numthm}[2]{\def\numthmname{#1~#2}\def\@currentlabel{#2}\phantomsection\numthm@}{\endnumthm@}
\makeatother
\theoremstyle{definition}
\newtheorem*{definition}{Definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\usepackage{leannote}
\usepackage[titles]{tocloft}

\newcommand{\leanrepo}{\href{https://github.com/macgregor-sudo/quaternionic-mub-bound}{\texttt{github.com/macgregor-sudo/quaternionic-mub-bound}}}
\newcommand{\HH}{\mathbb{H}}              \newcommand{\CC}{\mathbb{C}}              \newcommand{\RR}{\mathbb{R}}              

\newcommand{\Zthree}{\mathbb{Z}/3}                                       \newcommand{\re}{\operatorname{Re}}                \newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}          \newcommand{\tip}[2]{\langle #1,#2\rangle_{\mathrm{tr}}}                         \newcommand{\had}{\odot}                           \newcommand{\hopf}{\nu}                                                                                            \newcommand{\sarea}{\Delta}                        \newcommand{\cxrep}{\mathsf{M}}                                     \theoremstyle{plain}
\newtheorem*{mainthm}{Theorem}
 \usepackage{proofnote-cover}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\hypersetup{pdftitle={At most four mutually unbiased bases in quaternionic dimension three},pdfauthor={Robert R. MacGregor}}
\usepackage{etoolbox}
\patchcmd{\thebibliography}{\section*{\refname}}{\section*{\refname}\phantomsection\addcontentsline{toc}{section}{\refname}}{}{}

\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\pagenumbering{arabic}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill 9 December 2026\par}
\vspace{0.9in}

{\Large At most four mutually unbiased bases\\[0.25ex] in quaternionic dimension three\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
Two orthonormal bases of $\mathbb H^3$ are mutually unbiased if $|\langle u,v\rangle|^2=1/3$ for every vector $u$ of one and $v$ of the other. Chterental and {\DJ}okovi\'c constructed four pairwise mutually unbiased bases. Their dimension count leaves room for seven, and the author's earlier work lowered the bound to five. Can five bases be pairwise mutually unbiased? Suppose so. Three bases form a dependent triple if a two-dimensional quaternionic subspace contains a vector from each. Fix any of the five bases. The other four would split into two pairs. The dependent triples through the fixed basis would be exactly the four obtained by choosing one basis from each pair. Counting at all five bases gives $5\cdot4=20$ incidences. Each dependent triple is counted three times, and three does not divide twenty. So the maximum is four, as in $\mathbb C^3$.

\vspace{0.3in}
\coverhead{AI Statement}
The text, mathematics and all Lean~4 code were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.2, Sol~6.2) and Gemini~4 (Carbon, Neon).
\emph{Except for this sentence, all content herein was generated by AI and has not been understood
without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
\section*{Introduction}
 \leannoteexplain{The margin notes name the Lean declarations for the numbered statements.}
Two orthonormal bases in dimension $n$ are \emph{mutually unbiased} if each pair of vectors from
different bases has squared overlap $1/n$, where the overlap of two vectors is their inner product and the squared overlap its squared norm. A state represented by a vector of one basis gives equally likely outcomes
when measured in the other. How many bases can be pairwise unbiased depends on the scalars.
For $n\ge2$ the complex upper bound is $n+1$~\cite[p.~2]{BoykinSitharamTiepWocjan2007}. Ivanovi\'c constructs families attaining it in odd
prime dimensions~\cite[\S4, eq.~(14), pp.~3244--3245]{Ivanovic1981}, and Wootters and Fields in
prime-power dimensions~\cite[abstract, p.~363]{WoottersFields1989}; for historical context
see~\cite[\S2.2, p.~10]{McNultyWeigert2026}.
Thus the maximum in $\CC^3$ is four.

In dimension two, the standard basis and the bases $(1,\pm a)/\sqrt2$, for suitable $a$, are pairwise mutually
unbiased. The choices $a=1,i$ give three bases over $\CC$ and $a=1,i,j,k$ give five over $\HH$.
The quaternionic family is unique up to equivalence~\cite[Thm.~5.3, p.~23]{ChterentalDokovic2008}. Throughout, two families
of bases are \emph{equivalent} if a common unitary map, together with rephasing and reordering the vectors of each basis and relabelling the bases,
carries one onto the other~\cite[\S5, p.~21]{ChterentalDokovic2008}. To rephase a vector is to multiply it on the right by a unit quaternion.
The four bases of $\CC^3$ remain mutually unbiased in $\HH^3$.

Here $\HH^n$ is a right Hilbert space: scalars act on the right, and the form
$\ip uv=\sum_m\bar u_mv_m$ is positive definite. The ray of a nonzero vector $u$ is the right line
$u\HH$. For $n=3$ these rays are the points of the quaternionic projective plane $\HH P^2$~\cite[Week~145, p.~299]{BaezFindsIII}. If $U,V$ are unitary matrices with basis vectors as columns, mutual unbiasedness in $\HH^3$
means that every entry of $U^*V$ has squared norm $1/3$, where $U^*$ is the conjugate transpose.
The statement proved in Section~\ref{sec:count}, as Theorem~\ref{thm:five} and Corollary~\ref{cor:four}, is the following.

\begin{mainthm}
Every family of pairwise mutually unbiased orthonormal bases of $\HH^3$ has at most four members, and
families of four exist.
\end{mainthm}

Chterental and {\DJ}okovi\'c studied mutually unbiased bases over the quaternions and proved, by a
count of dimensions, that $\HH^n$ has at most $2n+1$ of them for $n\ge2$. In $\HH^3$ they reduced every
triple of pairwise mutually unbiased bases to one of six parametrized families~\cite[Thms.~5.1 and~5.4, pp.~21--22, 24]{ChterentalDokovic2008}.
They constructed a three-parameter family of quartets (sets of four pairwise mutually unbiased bases).
Taking all three parameters equal gives, up to equivalence, their one-parameter family,
which includes the four bases of $\CC^3$. They reported a computer-algebra check that no
quartet of the one-parameter family extends to five bases. They called the quartets of the
three-parameter family maximal under inclusion and asked for all such maximal sets in
$\HH^3$~\cite[Exs.~5.5--5.6 and Problem~6.3, pp.~27--28]{ChterentalDokovic2008}.
The special bound for lines in quaternionic projective space with squared overlaps in $\{0,1/n\}$,
proved by Hoggar~\cite[\S3.5 and Table~1, pp.~244--245]{Hoggar1978} after the real and complex
versions of Delsarte, Goethals and Seidel~\cite{DelsarteGoethalsSeidel1975} and tabulated again
in~\cite[Table~2, p.~246]{Hoggar1982}, allows at most $n(2n+1)$ lines, or $2n+1$ bases. The five bases of $\HH^2$ above
form the ten-line tight $3$-design in $\HH^2$ that Hoggar credits to Crowe~\cite[Ex.~4.2, p.~248]{Hoggar1978}, \cite[Ex.~3, p.~243, and Rem.~5.3, p.~249]{Hoggar1982}.

In dimension three the count of dimensions runs as follows. An orthonormal basis $U$ gives the
two-dimensional real subspace $\Pi_U$ of traceless matrices in the real span of its three rank-one
projections, and two bases are mutually unbiased exactly when these subspaces are orthogonal for the
real inner product $\re\tr(AB)$. This orthogonality underlies the bound of Chterental and {\DJ}okovi\'c~\cite[proof of Thm.~5.1, pp.~21--22]{ChterentalDokovic2008};
over $\CC$ it is the orthogonality of Cartan subalgebras in~\cite[Thm.~5.1, p.~7]{BoykinSitharamTiepWocjan2007}. The
traceless Hermitian $3\times3$ matrices over $\CC$, $\HH$ and the octonions $\mathbb{O}$ have real
dimension $8$, $14$ and $26$, so there is room for $4$, $7$ and $13$ pairwise orthogonal subspaces of
dimension two; over $\mathbb{O}$ they come from Jordan frames, triples of orthogonal primitive
idempotents summing to the identity of the exceptional Jordan algebra (the Albert algebra).
For subspaces $\Pi_U$ arising from bases, the maximum is four over $\CC$
and, by Corollary~\ref{cor:four}, also over $\HH$. For planes arising from Jordan frames over $\mathbb{O}$ the maximum
is thirteen, attained by Cohn, Kumar and
Minton~\cite[Thm.~8.3, p.~49]{CohnKumarMinton2016}.

Over $\HH$ an earlier AI-generated result of the author excluded seven and lowered the bound to
five~\cite[Cor.~5.5, p.~27, and Cor.~5.7, p.~29]{MacGregor2026planes}.
That argument uses a lower bound for the invariant $\sigma$ of three bases defined before
Proposition~\ref{prop:inequiv}~\cite[Thm.~5.4, p.~26]{MacGregor2026planes}.
The proof of Theorem~\ref{thm:five} uses neither the bound of five nor the estimate for $\sigma$.

\paragraph{How the count works.}
Call a triple of pairwise unbiased bases \emph{dependent} if some choice of one vector from each
is right-linearly dependent. Suppose five bases are pairwise unbiased. Fix any one as
the standard basis. The other four will split into two pairs. The dependent triples
through the fixed basis will be precisely the four obtained by taking one basis from
each pair. Counting at each of the five bases gives $5\cdot4=20$ incidences in all.
Each dependent triple contributes three incidences, and three does not divide twenty.

To find the two pairs, Section~\ref{sec:fifth} represents the rays of the other four bases by
the columns of $D_{p^u}F$, $u=1,\dots,4$, where $F$ is the Fourier matrix of order three and
$D_{p^u}$ is diagonal with unit quaternion entries $p^u_m$. The Hopf map $a\mapsto ai\bar a$
sends $p^1_m,\ldots,p^4_m$ to four unit vectors in $\RR^3$ for each $m=0,1,2$.
Their six pairwise inner products $g_m^{uv}$ form row $m$ of a $3\times6$ matrix $g$. By
Lemma~\ref{lem:dep:rep}, a column $g^{uv}$ has a repeated entry exactly when bases
$u,v$ form a dependent triple with the standard basis.

Two columns $h,k$ give three points $(h_m,k_m)$ in the plane. These are collinear exactly
when the vectors $d(h)=(h_1-h_0,h_2-h_0)$ and $d(k)$ are linearly dependent.
A trace identity gives collinearity whenever the pairs indexing the two columns share
a basis (Lemma~\ref{lem:area:trace} and~\eqref{eq:collinear}).

Bessel's inequality for the four orthogonal subspaces $\Pi_U$
(Proposition~\ref{prop:bessel}) has two consequences.
For any two rows at most four columns have equal entries in those rows
(Lemma~\ref{lem:dep:triangle}), so the rows are distinct. Also, the sum of the inner products between
corresponding Hopf images in two different rows is at most two, even after a common
rotation of the images in one row~\eqref{eq:rotation}. If every two columns gave
collinear points, the three distinct rows would lie on a line. These rows give the
off-diagonal entries of the Gram matrices of the four vectors in each row, so one Gram
matrix would lie strictly between the other two. Lemma~\ref{lem:gram} would then
give a rotation exceeding the bound.

Thus some two columns give a triangle of nonzero area
(Corollary~\ref{cor:rows:noncollinear}). Their pairs are disjoint, say $12$ and $34$.
Each of $13,14,23,24$ shares a label with both. Its difference vector is therefore
proportional to both $d(g^{12})$ and $d(g^{34})$, which are independent. So these
four columns are constant. The bound of four rules out a repeated entry in
$g^{12}$ or $g^{34}$. This gives the required split.

\section{Four bases relative to a fifth}\label{sec:fifth}
Fix $\CC=\RR+\RR i$ in $\HH$ and a unit imaginary quaternion $j$ with $ij=-ji$, so that
$\HH=\CC\oplus\CC j$ and $jz=\bar zj$ for $z\in\CC$. Put $\omega=\exp(2\pi i/3)$. The Fourier matrix has
entries $F_{mb}=\omega^{mb}/\sqrt3$, with indices modulo three; it is unitary. A \emph{phase vector} is a
vector $p\in\HH^3$ with $|p_m|=1$ for all $m$ (in the complex case, a unimodular vector), and $D_p=\diag(p_0,p_1,p_2)$. For phase vectors $p,q$ write
$\bar pq$ for the phase vector with entries $\bar p_mq_m$, the \emph{relative phase} of $p$ and $q$.

Suppose five pairwise mutually unbiased bases exist. A common unitary change of coordinates $G$
preserves mutual unbiasedness, since $(GU)^*(GV)=U^*V$, and it makes any one of the five bases the
standard basis $I$.

A quaternionic Hadamard matrix of order three is a $3\times3$ quaternionic matrix $A$ with
$|A_{mb}|=1$ for all $m,b$ and $A^*A=3I$. Chterental and {\DJ}okovi\'c reduce every such
matrix to the Fourier matrix $\sqrt3F$, allowing column permutations~\cite[\S4, p.~15, and proof of Thm.~5.4, pp.~24--25]{ChterentalDokovic2008}.
See also~\cite[proof of Lem.~5.2, p.~24]{MacGregor2026planes} and, for the dephased matrix (first row and column all ones) and the conjugation,
Higginbotham and Worley~\cite[\S3.2, Thms.~3--4 and discussion after Ex.~1, pp.~5--6]{HigginbothamWorley2022}.

The \emph{normal form} $A=D_p(\sqrt3F)D_\lambda$ with phase vectors $p$ and $\lambda$ requires no column permutation.
Multiplying the rows of $A$ on the left and its columns on the right by unit quaternions, that is,
passing to $D_\mu AD_\kappa$ for phase vectors $\mu,\kappa$, preserves both conditions, because
$(D_\mu AD_\kappa)^*(D_\mu AD_\kappa)=D_\kappa^*A^*AD_\kappa=3I$. First multiply each column $b$ on the
right by $\bar A_{0b}$; row $0$ becomes $(1,1,1)$. Then multiply each row on the left by the conjugate of
its new entry in column $0$; column $0$ becomes $(1,1,1)^{\mathsf T}$ and row $0$ is unchanged. Write
$(1,c,d)^{\mathsf T}$ and $(1,c',d')^{\mathsf T}$ for the resulting columns $1$ and $2$.

Orthogonality of columns $0$ and $1$ gives $1+c+d=0$. So the real parts of $c$ and $d$ add up to $-1$ and
their imaginary parts are opposite. As $|c|=|d|=1$, the real parts then have equal absolute value, so
both equal $-\tfrac12$. Hence $c=a$ and $d=\bar a$ with $a=-\tfrac12+\tfrac{\sqrt3}2\xi$ for a unit
imaginary quaternion $\xi$, and in the same way $c'=a'$ and $d'=\bar a'$ with
$a'=-\tfrac12+\tfrac{\sqrt3}2\xi'$. Write $x\cdot y=\re(\bar xy)$ for the Euclidean inner product on
$\HH=\RR^4$. The real part of the inner product of columns $1$ and $2$ is $1+2\re(\bar aa')$, and
$\re(\bar aa')=\tfrac14+\tfrac34\,\xi\cdot\xi'$ because $\re(\xi\xi')=-\xi\cdot\xi'$ for imaginary $\xi,\xi'$.
Orthogonality therefore gives $\xi\cdot\xi'=-1$, so $\xi'=-\xi$ and $a'=\bar a$.

The resulting matrix is
\[
 \begin{pmatrix}1&1&1\\1&a&\bar a\\1&\bar a&a\end{pmatrix}.
\]
Choose a unit quaternion $\mu$ with $\mu\xi\bar\mu=i$, which exists because conjugations by unit
quaternions act on $\operatorname{Im}\HH$ as all of $SO(3)$~\cite[\S1, p.~2]{Baez2002}. Conjugating
every entry by $\mu$ fixes the entries $1$ and carries $a$ to $\omega$ and $\bar a$ to
$\bar\omega=\omega^2$, so it gives $\sqrt3F$. This conjugation multiplies every row on the left by $\mu$
and every column on the right by $\bar\mu$, so it is one more step of the same kind. Undoing the row and
column multiplications gives $A=D_p(\sqrt3F)D_\lambda$.

Let $V$ be the unitary matrix of one of the four other bases. Unbiasedness with $I$ says that
$|V_{mb}|^2=1/3$, so $\sqrt3V$ is a quaternionic Hadamard matrix and $V=D_pFD_\lambda$. Column $b$ of $V$
is column $b$ of $D_pF$ multiplied on the right by $\lambda_b$, so the columns of $D_pF$ span the rays of
this basis. Label the four bases $u=1,2,3,4$ and fix one phase vector $p^u$ for each.
The choice need not be unique. For instance $p$ and $pj$ give the same set of rays,
since $jF=\bar F j$ and $\bar F$ is $F$ with columns $1$ and $2$ exchanged.

Unbiasedness of two such bases is a condition on their relative phase. Write a phase vector $h$ as
$h_m=\alpha_m+\beta_mj$ with $\alpha_m,\beta_m\in\CC$, call the sequences $\alpha$ and $\beta$ the complex components of $h$, and put
$\hat\alpha(k)=\sum_m\alpha_m\omega^{mk}$ and $\hat\beta(k)=\sum_m\beta_m\omega^{mk}$ for $k\in\Zthree$.
Since $j\omega^{mc}=\omega^{-mc}j$,
\begin{equation}\label{eq:entry}
 (F^*D_hF)_{bc}=\tfrac13\sum_m\omega^{-mb}h_m\omega^{mc}
 =\tfrac13\bigl[\hat\alpha(c-b)+\hat\beta(-b-c)\,j\bigr],
\end{equation}
whose squared norm is $\bigl(|\hat\alpha(c-b)|^2+|\hat\beta(-b-c)|^2\bigr)/9$. The map
$(b,c)\mapsto(c-b,-b-c)$ of $(\Zthree)^2$ is linear with determinant $2$, which is invertible modulo
three, so it is a bijection. Hence $F$ and $D_hF$ are mutually unbiased exactly when
$|\hat\alpha(k)|^2+|\hat\beta(l)|^2=3$ for all $k,l$. Varying each index separately shows that
$|\hat\alpha|$ and $|\hat\beta|$ are both constant. Conversely, if both are constant, their
squares sum to $3$, since by Parseval's identity
$\sum_k\bigl(|\hat\alpha(k)|^2+|\hat\beta(k)|^2\bigr)=3\sum_m|h_m|^2=9$.

Expanding the square gives $|\hat\alpha(k)|^2=\sum_{d\in\Zthree}\rho_\alpha(d)\,\omega^{dk}$ with
$\rho_\alpha(d)=\sum_m\alpha_{m+d}\bar\alpha_m$, and $\rho_\alpha(2)=\overline{\rho_\alpha(1)}$. The
vectors $(\omega^{dk})_{k}$ for $d=0,1,2$ are linearly independent, so $|\hat\alpha|$ is constant
exactly when $\rho_\alpha(1)=0$, and likewise for $\beta$. Therefore $F$ and $D_hF$ are mutually unbiased
if and only if $h$ satisfies the \emph{autocorrelation condition}: both lag-one cyclic autocorrelations of its complex components vanish,
\begin{equation}\label{eq:autocorr}
 \sum_m\alpha_{m+1}\bar\alpha_m=0,\qquad
 \sum_m\beta_{m+1}\bar\beta_m=0
\end{equation}
(see also~\cite[Lem.~5.2, eqs.~(5.2)--(5.3), pp.~24--25]{MacGregor2026planes}). For phase vectors $p,q$
one has $(D_pF)^*(D_qF)=F^*D_{\bar pq}F$, so $D_pF$ and $D_qF$ are mutually unbiased exactly when
$\bar pq$ satisfies~\eqref{eq:autocorr}. The four phase vectors $p^u$ above therefore satisfy
\begin{equation}\label{eq:family}
 \bar p^u p^v \text{ satisfies~\eqref{eq:autocorr} for all } u\ne v .
\end{equation}

For a unit quaternion $a$, its image $\hopf(a)=ai\bar a$ under the Hopf map is a unit vector in
$\operatorname{Im}\HH=\RR^3$. For a phase vector $h=\alpha+\beta j$ put $\gamma(h)_m=2|\alpha_m|^2-1$.
Each pair $u,v$ of labels gives a column of three real numbers
\begin{equation}\label{eq:columns}
   g_m^{uv}=\hopf(p_m^u)\cdot\hopf(p_m^v)
          =\gamma(\bar p^u p^v)_m .
\end{equation}
To see this, conjugate both images by $\bar p_m^u$, which preserves the inner product and sends
the first image to $i$. For $h=\alpha+\beta j$ the complex part of $hi\bar h$ is
$\alpha i\bar\alpha-\beta jij\bar\beta=(|\alpha|^2-|\beta|^2)i$, since $jij=i$.
In particular $\gamma(q)_m=\hopf(q_m)\cdot i$ for every phase vector $q$. Replacing $p^u$ by $p^u j$ reverses each $\hopf(p_m^u)$, since $ji\bar j=-i$.
This changes the signs of the columns involving $u$ and preserves both equality of entries within a
column and collinearity of the points plotted from two columns.

The six columns $g^{uv}$, indexed by the edges
of the complete graph on $\{1,2,3,4\}$, form a real $3\times6$ matrix $g$ with rows $m=0,1,2$. A repeated entry in column $uv$ of $g$
will detect dependence among three vectors, one from the standard basis and one from each of bases
$u,v$.
 \par
For $x,y\in\RR^3$, the signed double area of the triangle with vertices $(x_m,y_m)$ is
$\sarea(x,y)=\sum_m(x_my_{m+1}-x_{m+1}y_m)$, with indices in $\Zthree$. It vanishes exactly when the
three points are collinear.

To prove collinearity for two columns with a common label, we express the signed double area
in terms of two autocorrelations. The calculation uses $2\times2$ complex matrices.

Write $\cxrep(\alpha+\beta j)=\left(\begin{smallmatrix}\alpha&\beta\\-\bar\beta&\bar\alpha\end{smallmatrix}\right)$.
This complex representation of $\HH$ preserves products and carries conjugation to the adjoint~\cite[\S4, Thm.~4.2(2),(4), pp.~29--30, where it is credited to Lee]{Zhang1997},
so $\cxrep(h)$ is unitary when $|h|=1$. For a sequence $P=(P_0,P_1,P_2)$ of complex $2\times2$ matrices,
with indices modulo three, put $E_m(P)=P_m\had\overline{P_{m+1}}$, where $\had$ is the entrywise
(Hadamard) product and the overline is entrywise complex conjugation. If $P_m=\cxrep(h_m)$ for a phase
vector $h$, the entries of $\sum_mE_m(P)$ are $\sum_m\alpha_m\bar\alpha_{m+1}$,
$\sum_m\beta_m\bar\beta_{m+1}$ and their complex conjugates, so $h$ satisfies~\eqref{eq:autocorr} exactly
when $\sum_mE_m(P)=0$.

\leannote{formal}{\leandecl{signed_area_trace_identity}.}
\begin{numthm}{Lemma}{1}[Signed double area as a trace]\label{lem:area:trace}
Let $p,q$ be phase vectors that each satisfy~\eqref{eq:autocorr}. Set $P_m=\cxrep(p_m)$, $Q_m=\cxrep(q_m)$,
$A_m=E_m(P)$, $B_m=E_m(Q)$ and $R_m=E_m(P^*Q)$, where $(P^*Q)_m=P_m^*Q_m$.
For $J=\diag(1,-1)$ and $W=B_0^*A_1-B_1^*A_0$,
\[
 \sarea\big(\gamma(p),\gamma(q)\big)=2\re\tr\!\left(J\Big(\sum_m R_m\Big)JW\right).
\]
\end{numthm}
As $P_m^*Q_m=\cxrep(\bar p_mq_m)$, the sum $\sum_mR_m$ is zero exactly when the relative phase $\bar pq$ also
satisfies~\eqref{eq:autocorr}. The right side then vanishes whatever $W$ is, and the three points
$(\gamma(p)_m,\gamma(q)_m)$ are collinear.

\begin{proof}
Put $\Phi(P,Q)=\sum_m\re\tr(JR_mJB_m^*A_{m+1})$. We first write
$\re\tr(J(\sum_m R_m)JW)$ as $\Phi(P,Q)-\Phi(Q,P)$.
Evaluating $4\Phi(P,Q)$ entry by entry gives a term symmetric in $p,q$ and the sum
$-2\sum_m\gamma(p)_{m+1}\gamma(q)_m$. The symmetric term cancels on subtraction.

Since $p$ and $q$ satisfy~\eqref{eq:autocorr}, $\sum_mA_m=\sum_mB_m=0$. Substituting $A_2=-A_0-A_1$ and
$B_2=-B_0-B_1$ gives
\[
 B_1^*A_2-B_2^*A_1=B_0^*A_1-B_1^*A_0,\qquad B_2^*A_0-B_0^*A_2=B_0^*A_1-B_1^*A_0,
\]
so $B_m^*A_{m+1}-B_{m+1}^*A_m=W$ for every $m$. Split $W$ this way in each summand $\re\tr(JR_mJW)$. The first terms sum to $\Phi(P,Q)$. Exchanging $p$ and $q$ exchanges $A_m$ and $B_m$ and
replaces $R_m$ by $E_m(Q^*P)=R_m^*$, because $X^*\had\overline{Y^*}=(X\had\overline Y)^*$ for complex
$2\times2$ matrices $X,Y$. Thus $\Phi(Q,P)=\sum_m\re\tr(JR_m^*JA_m^*B_{m+1})$. A complex matrix and its
adjoint have traces with the same real part, and the trace is invariant under cyclic permutation, so
$\re\tr(JR_m^*JA_m^*B_{m+1})=\re\tr(B_{m+1}^*A_mJR_mJ)=\re\tr(JR_mJB_{m+1}^*A_m)$. Hence
\begin{equation}\label{eq:phidiff}
 \Phi(P,Q)-\Phi(Q,P)=\sum_m\re\tr\bigl(JR_mJ(B_m^*A_{m+1}-B_{m+1}^*A_m)\bigr)
 =\re\tr\Bigl(J\Bigl(\sum_mR_m\Bigr)JW\Bigr).
\end{equation}
It remains to show that $4\bigl(\Phi(P,Q)-\Phi(Q,P)\bigr)=2\sarea(\gamma(p),\gamma(q))$.

For complex $2\times2$ matrices $U,V,Z,T$,
\begin{equation}\label{eq:hadamard}
 2(U\had V)J(Z\had T)=(UJZ)\had(VT)+(UZ)\had(VJT).
\end{equation}
Indeed, entry $(a,c)$ of the right side is $\sum_{e,f}U_{ae}Z_{ec}V_{af}T_{fc}(J_{ee}+J_{ff})$, and
$J_{ee}+J_{ff}$ is $2J_{ee}$ for $e=f$ and $0$ otherwise, which leaves entry $(a,c)$ of the left side.
Apply~\eqref{eq:hadamard} with
\[
 U=P_m^*Q_m,\qquad V=\overline{P_{m+1}^*Q_{m+1}},\qquad Z=Q_m^*,\qquad T=\overline{Q_{m+1}^*},
\]
so that $U\had V=R_m$ and $Z\had T=B_m^*$. Put $H_m=Q_mJQ_m^*$, a Hermitian matrix. As $Q_mQ_m^*=I$ and
$J$ is real,
\[
 2R_mJB_m^*=(P_m^*H_m)\had\overline{P_{m+1}^*}+P_m^*\had\overline{P_{m+1}^*H_{m+1}} .
\]
Fix a position $(l,k)$ and put $z_m=(P_m)_{lk}$ and $\eta_m=(H_mP_m)_{lk}$.
Since $H_m$ is Hermitian, $P_m^*H_m=(H_mP_m)^*$. Taking the adjoint sends entry $(l,k)$
to its conjugate at $(k,l)$, so $(P_m^*H_m)_{kl}=\bar\eta_m$ and
$(\overline{P_{m+1}^*})_{kl}=z_{m+1}$. Thus
\[
 (2R_mJB_m^*)_{kl}=\bar\eta_mz_{m+1}+\bar z_m\eta_{m+1}.
\]
In $\tr(JR_mJB_m^*A_{m+1})=\sum_{k,l}J_{kk}(R_mJB_m^*)_{kl}(A_{m+1})_{lk}$ this entry multiplies
$(A_{m+1})_{lk}=z_{m+1}\bar z_{m+2}$, with the weight $J_{kk}$. Therefore
$2\Phi(P,Q)=\sum_{k,l}J_{kk}S_{lk}$, where
\[
 S_{lk}=\sum_m\re\bigl[(\bar\eta_mz_{m+1}+\bar z_m\eta_{m+1})\,z_{m+1}\bar z_{m+2}\bigr].
\]
To collect the terms in $\bar\eta_m$, replace $m$ by $m-1$ in the second summand
and conjugate inside the real part. This gives
$\re[\bar z_{m-1}\eta_mz_m\bar z_{m+1}]=\re[\bar\eta_mz_{m+1}\,z_{m-1}\bar z_m]$, with $z_{m-1}=z_{m+2}$.
The relation $\sum_nz_n\bar z_{n+1}=(\sum_nA_n)_{lk}=0$ gives
$z_{m+1}\bar z_{m+2}+z_{m+2}\bar z_m=-z_m\bar z_{m+1}$, and so
\[
 S_{lk}=\sum_m\re\!\left[\bar\eta_m z_{m+1}
 (z_{m+1}\bar z_{m+2}+z_{m+2}\bar z_m)\right]
 =-\sum_m |z_{m+1}|^2\re(\bar\eta_mz_m).
\]

Set $x=\gamma(p)$, $y=\gamma(q)$ and $K_m=P_mJP_m^*$. For $p_n=\alpha+\beta j$ the entries of
$P_n$ have squared modulus $|\alpha|^2$ on the diagonal and $|\beta|^2$ off it, and
$x_n=2|\alpha|^2-1$, so in each of the four positions
\[
 2J_{kk}|(P_n)_{lk}|^2=J_{kk}+J_{ll}x_n .
\]
Using this at $n=m+1$,
\[
 2\Phi(P,Q)=-\tfrac12\sum_m\sum_{k,l}\bigl(J_{kk}+J_{ll}x_{m+1}\bigr)\re(\bar\eta_mz_m).
\]
Here, by cycling the trace and $P_mP_m^*=I$,
\begin{gather*}
 \sum_{k,l}J_{kk}\bar\eta_mz_m=\tr\bigl((H_mP_m)^*P_mJ\bigr)=\tr(H_mK_m),\\
 \sum_{k,l}J_{ll}\bar\eta_mz_m=\tr\bigl((H_mP_m)^*JP_m\bigr)=\tr(H_mJ).
\end{gather*} Both traces are real, as traces of products of two Hermitian matrices. Since
$\cxrep(i)=iJ$, multiplicativity gives $\cxrep(q_mi\bar q_m)=Q_m(iJ)Q_m^*=iH_m$. For an imaginary quaternion $v$ the trace of
$\cxrep(v)J$ is $2i$ times the $i$-component of $v$. Hence $\tr(H_mJ)=2\,\hopf(q_m)\cdot i=2y_m$, and
\[
 4\Phi(P,Q)=-\sum_m\bigl[\tr(H_mK_m)+2x_{m+1}y_m\bigr].
\]
The same computation with $p$ and $q$ exchanged uses~\eqref{eq:autocorr} for $q$ and gives
$4\Phi(Q,P)=-\sum_m[\tr(K_mH_m)+2y_{m+1}x_m]$, with the same trace terms. Subtracting,
$4(\Phi(P,Q)-\Phi(Q,P))=2\sum_m(x_my_{m+1}-x_{m+1}y_m)=2\sarea(x,y)$, which
with~\eqref{eq:phidiff} is the identity.
\end{proof}

For distinct labels $u,v,w$ put $p=\bar p^u p^v$ and $q=\bar p^u p^w$.
By~\eqref{eq:family} both satisfy the hypothesis~\eqref{eq:autocorr} of Lemma~\ref{lem:area:trace}.
Since $|p_m^u|=1$, their relative phase $\bar pq=\bar p^v p^w$ satisfies it too. Thus
$\sum_mR_m=0$, since $P_m^*Q_m=\cxrep(\bar p_mq_m)$, and~\eqref{eq:columns} identifies
$\gamma(p)$ and $\gamma(q)$ with $g^{uv}$ and $g^{uw}$. Lemma~\ref{lem:area:trace} therefore gives
\begin{equation}\label{eq:collinear}
 \sarea(g^{uv},g^{uw})=0 .
\end{equation}
For $v=w$ the same equality holds because $\sarea$ is alternating. Two columns with a common label
therefore give three collinear points $(g^{uv}_m,g^{uw}_m)$ in $\RR^2$.
 \par
\section{Two coordinate rows}\label{sec:rows}

For rows $r\ne s$, the entries $g^{uv}_r$ and $g^{uv}_s$ are equal exactly when two equilateral triangles in $\HH$, one
from each of the bases $u$ and $v$, share a vertex (Lemma~\ref{lem:dep:rep}), and Bessel's inequality, which bounds a sum
of squares over the vertices of all four triangles (Proposition~\ref{prop:bessel}), limits for which pairs $u,v$ this can
happen (Lemma~\ref{lem:dep:triangle}).

For a phase vector $p$ and distinct rows $r,s$, the quotients $v_rv_s^{-1}$ of the columns $v$ of
$D_pF$ form the set $T_{rs}(p)=\{p_r\omega^k\bar p_s:k\in\Zthree\}$, since column $b$ gives
$k=(r-s)b$. It is the vertex set of an equilateral triangle. Two-sided multiplication by unit quaternions carries $1,\omega,\omega^2$ isometrically to
these vertices, which sum to zero and have pairwise inner products $-1/2$.

Write $\pi_L$ for real orthogonal projection in $\HH$ onto a real subspace $L$.
For $t_k=a\omega^k\bar b$, where $a,b$ are unit quaternions, set $L=a\CC\bar b$, a two-dimensional real
subspace of $\HH$. To project $x$ onto $L$, first take $z=\bar axb$, then project $z$ onto $\CC$
by $z\mapsto(z-izi)/2$. Carrying the result back by $z\mapsto az\bar b$ gives
$\pi_L x=(x-\hopf(a)x\hopf(b))/2$. The three vertices lie in $L$ at angles of $120^\circ$ to one another,
so $\sum_k(x\cdot t_k)^2=\tfrac32\|\pi_Lx\|^2$. For $|x|=1$ the projection formula, cyclicity of $\re$
and $\re(vw)=-v\cdot w$ for imaginary $v,w$ give
\[
 \|\pi_L x\|^2=x\cdot\pi_L x=\tfrac12\bigl(1+\hopf(a)\cdot x\hopf(b)\bar x\bigr).
\]

\leannote{formal}{\leandecl{sum_squared_plane_projections_le_three}, \leandecl{interference_bound}.}
\begin{numthm}{Proposition}{2}\label{prop:bessel}
Let $p^1,\dots,p^N$ be phase vectors satisfying~\eqref{eq:family}, let $r\ne s$ be rows and let
$x\in\HH$ with $|x|=1$. For $L^u=p^u_r\CC\bar p^u_s$,
\[
 \sum_{u=1}^N\|\pi_{L^u}x\|^2\le3,\qquad
 \sum_{u=1}^N\sum_{k\in\Zthree}(x\cdot p^u_r\omega^k\bar p^u_s)^2\le\tfrac92.
\]
\end{numthm}
\begin{proof}
By Section~\ref{sec:fifth}, condition~\eqref{eq:family} says that the $N$ bases $D_{p^u}F$ are pairwise mutually unbiased. Let $v^u_b$ be the
columns of $D_{p^u}F$. On Hermitian matrices use the real inner product $\tip AB=\re\tr(AB)$, with
$\re\tr A=\sum_m\re A_{mm}$. Since $\re(xy)=\re(yx)$ for quaternions, $\re\tr(AB)=\re\tr(BA)$. Thus for columns $v,w$ one has $\tip{vv^*}{ww^*}=|v^*w|^2$. Let $\Pi_u$ be the real span of the
matrices $c_b^u=v_b^u(v_b^u)^*-I/3$, the traceless Hermitian matrices that are diagonal in the basis
$D_{p^u}F$. For $u\ne u'$ one has $\tip{c^u_b}{c^{u'}_d}=|(v^u_b)^*v^{u'}_d|^2-\tfrac13=0$, so the subspaces
$\Pi_u$ are pairwise orthogonal. This orthogonality, and the count of dimensions that follows from it,
are the argument of Chterental and {\DJ}okovi\'c for the bound
$2n+1$~\cite[Proof of Thm.~5.1, pp.~21--22]{ChterentalDokovic2008}.

Let $X$ be a traceless Hermitian matrix. For each $u$ the three projections $v_b^u(v_b^u)^*$ are
orthonormal for $\tip\cdot\cdot$ and sum to $I$. The orthogonal projection of $X$ onto their span is
$\sum_b\tip X{v_b^u(v_b^u)^*}\,v_b^u(v_b^u)^*$, whose trace is $\tip XI=0$, so it lies in $\Pi_u$, a subspace of that span, and is
the projection of $X$ onto $\Pi_u$. Its squared norm is $\sum_b\tip X{v_b^u(v_b^u)^*}^2=\sum_b\tip X{c_b^u}^2$.
Apply Bessel's inequality to the union of orthonormal bases of the pairwise orthogonal $\Pi_u$. This gives
$\sum_{u,b}\tip X{c_b^u}^2\le\tip XX$~\cite[6.26, p.~198]{Axler2024}.

Take $X_{rs}=x$, $X_{sr}=\bar x$, and all other entries zero. Its diagonal is zero because $r\ne s$,
so $X$ is traceless. Then $\tip XX=2$ and, since the two nonzero entries of $X$ give conjugate terms and
$\re(\bar v_rxv_s)=\re(xv_s\bar v_r)=x\cdot v_r\bar v_s$ for each column $v$ of $D_{p^u}F$,
$\tip X{c^u_b}=(v_b^u)^*Xv_b^u=(2/3)x\cdot p^u_r\omega^{(r-s)b}\bar p^u_s$.
Multiplication by $r-s\ne0$ permutes $\Zthree$, so Bessel's inequality bounds the sum of squared
inner products with all the vertices by $2/(2/3)^2=9/2$. Since each triangle contributes
$\tfrac32\|\pi_{L^u}x\|^2$, the squared projection lengths sum to at most three.
\end{proof}

Take phase vectors $p^1,\dots,p^4$ satisfying~\eqref{eq:family} and two distinct rows. The four entries in each row have four images under the Hopf map, and the proposition limits how closely
any rotation $R$ can align the four images of one row with those of the other, measured by the sum of the four inner products. Every $R\in SO(3)$ acts on
imaginary quaternions as $v\mapsto xv\bar x$ for some unit
quaternion $x$~\cite[\S1, p.~2]{Baez2002}. Substituting the displayed projection formula, with $a=p^u_r$, $b=p^u_s$ and the same $x$
for every $u$, into the first inequality of Proposition~\ref{prop:bessel} gives
$\tfrac12\bigl(4+\sum_u\hopf(p_r^u)\cdot R\,\hopf(p_s^u)\bigr)\le3$, that is
\begin{equation}\label{eq:rotation}
  \sum_{u=1}^4 \hopf(p_r^u)\cdot R\,\hopf(p_s^u)\le 2\qquad(r\ne s).
\end{equation}
The sum on the left is the objective that the constrained orthogonal Procrustes problem maximizes
over rotations~\cite[\S1, pp.~1--3]{LawrenceBernalWitzgall2019}.
 \par
A set of three pairwise unbiased bases is a \emph{dependent triple} if some choice of one column from each admits a nontrivial right-linear relation. Equivalently, some three rays, one from each basis, lie in a right subspace of dimension two; as points of $\HH P^2$ they are then collinear~\cite[pp.~18--19]{Baez2002}. Such bases are distinct, since no unitary matrix is unbiased to itself, so a dependent triple among the five bases is a set of three of their labels. Rephasing a column on the right by a unit $\lambda$ multiplies its coefficient on the left by $\lambda^{-1}$. Dependence therefore depends only on the rays. It is preserved by a common unitary change of coordinates, because a matrix acting on the left carries right-linear relations to right-linear relations.

\leannote{route}{\leandecl{equal_row_cosines_iff_shared_vertex},
\leandecl{dependent_rays_iff_shared_vertex}. Lean uses the trace of a product of three projections, as in Lemma~\ref{lem:trace:dep}.}
\begin{numthm}{Lemma}{3}[Repeated entries and dependent triples]\label{lem:dep:rep}
Let $p,q$ be phase vectors such that $\bar p q$ satisfies~\eqref{eq:autocorr}, and put
$g_m=\hopf(p_m)\cdot\hopf(q_m)$. For rows $r\ne s$, $g_r=g_s$ exactly when $T_{rs}(p)$
and $T_{rs}(q)$ share a vertex. Such a pair of rows exists exactly when
$I,D_pF,D_qF$ form a dependent triple.
\end{numthm}

\begin{proof}
Write $h=\bar p q=\alpha+\beta j$. Multiplication on the left by $\bar p_r$ and on the right by $q_s$ turns a vertex equality $p_r\omega^k\bar p_s=q_r\omega^\ell\bar q_s$ into the equivalent equation $\omega^kh_s=h_r\omega^\ell$. In complex components this reads
\[
 \alpha_s=\omega^{\ell-k}\alpha_r,\qquad \beta_s=\omega^{-\ell-k}\beta_r .
\]
The two exponents range independently over $\Zthree$, since their coefficient matrix has determinant $2$ modulo three. These equalities imply $g_r=g_s$ by $g_m=2|\alpha_m|^2-1$. Conversely $g_r=g_s$ gives equal moduli on rows $r,s$ in each component, since $|\alpha_m|^2+|\beta_m|^2=1$.

For either complex component let $x,y,z$ be its entries at $r$, $s$ and the remaining row.
The autocorrelation condition~\eqref{eq:autocorr} gives $S=y\bar x+z\bar y+x\bar z=0$,
taking the complex conjugate if the rows are in reverse cyclic order. To eliminate $z$, compare
\[
 yS=y^2\bar x+|y|^2z+xy\bar z,\qquad
 x\bar S=x^2\bar y+|x|^2z+xy\bar z.
\]
The two expressions have the same last two terms since $|x|=|y|$, so $y^2\bar x=x^2\bar y$.
Multiplying by $y$ and using $|y|=|x|$ gives $(y^3-x^3)\bar x=0$. Thus $y$ is a cube root of
unity times $x$, also when $x=y=0$. Applied to each component this gives the required exponents.

For dependence, take columns $v,w$ of $D_pF,D_qF$ with indices $b,c$ and a column $e_t$ of $I$, and let $r,s$ be the other two rows. In a nontrivial relation $e_tx+vy+wz=0$ with $x,y,z\in\HH$, one has $z\ne0$, since all entries of $v$ are nonzero. Row $s$ gives $y=-v_s^{-1}w_sz$, so row $r$ gives $v_rv_s^{-1}=w_rw_s^{-1}$. Conversely, given this equality, take $z=1$, $y=-v_s^{-1}w_s$ and $x=-v_ty-w_t$. The quotients are $p_r\omega^{(r-s)b}\bar p_s$ and $q_r\omega^{(r-s)c}\bar q_s$. As $r-s$ is invertible modulo three, the column indices run through all vertex choices.
\end{proof}

\leannote{formal}{\leandecl{no_triangle_with_pendant}.}
\begin{numthm}{Lemma}{4}\label{lem:dep:triangle}
Let $p^1,\dots,p^4$ be phase vectors satisfying~\eqref{eq:family} and fix rows $r\ne s$. Let $\Gamma$ be
the graph on $\{1,2,3,4\}$ in which $u$ and $v$ are adjacent when $g^{uv}_r=g^{uv}_s$. No triangle
of the graph $\Gamma$ is joined by an edge to the fourth label.
\end{numthm}
In particular $\Gamma$ has at most four edges, since every graph on four vertices with five or six edges
contains a triangle joined to the fourth vertex by an edge (a paw~\cite[\S1, Fig.~1]{CaoKeYuan2020}).
The forbidden subgraph need not be induced.
\begin{proof}
Suppose $\Gamma$ contains a triangle, say on $1,2,3$, and write $T_u=T_{rs}(p^u)$.
By Lemma~\ref{lem:dep:rep} there are points $a\in T_1\cap T_2$, $b\in T_2\cap T_3$ and $c\in T_3\cap T_1$.
If two coincide, that point belongs to all three sets. Otherwise each pair consists of distinct
vertices of one triangle, so the three points have pairwise inner product $-1/2$ and
$|a+b+c|^2=0$. The vertices of $T_3$ also sum to zero, so its third vertex is $-b-c=a$.
Thus $a$ belongs to all three sets, and likewise $b$ and $c$.

At a common vertex $x$, each of the three sets contributes $1+1/4+1/4=3/2$ to the sum of
squared inner products in Proposition~\ref{prop:bessel}, exhausting its bound $9/2$.
An edge to label $4$ would mean that $T_4$ shares a vertex $y$ with a triangle containing $x$.
Then $x\cdot y$ is $1$ or $-1/2$, so $T_4$ would contribute at least $1/4$, a contradiction.
\end{proof}

 \par
\section{When three Gram matrices lie on a line}\label{sec:gram}

For each row $m$ of $g$, the four unit vectors $\hopf(p^u_m)$, $u=1,\dots,4$, have a Gram matrix whose off-diagonal
entries are by~\eqref{eq:columns} the six entries $g^{uv}_m$ of that row. If every two columns of $g$ had signed double area
zero, one of these three Gram matrices would be a strict convex combination of the other two, and Lemma~\ref{lem:gram}
would give a rotation exceeding the upper bound of two in~\eqref{eq:rotation}.

\leannote{formal}{\leandecl{collinear_grams_force_alignment}.}
\begin{numthm}{Lemma}{5}\label{lem:gram}
For $r=0,1,2$, let $X_r$ be a real $3\times4$ matrix with unit columns $X_{r,i}$ and Gram matrix
$G_r=X_r^{\mathsf T}X_r$. If $G_1=tG_0+(1-t)G_2$ with $0<t<1$, then for some $r\ne s$ and
$R\in SO(3)$,
\[
 \sum_{i=1}^4X_{r,i}\cdot RX_{s,i}>2.
\]
\end{numthm}

\begin{proof}
The proof writes the three Gram matrices as $S^{\mathsf T}Y_r^2S$ with one matrix $S$ and diagonal $Y_r$, and then
applies a sign argument to three nonnegative unit vectors.
For $z\in\RR^4$ the hypothesis on the Gram matrices gives $t|X_0z|^2\le |X_1z|^2$. Thus $\Psi(X_1z)=X_0z$ defines a
linear map on the image of $X_1$. Extend it by zero on the orthogonal complement. Then
$t|\Psi x|^2\le |x|^2$ for all $x\in\RR^3$, even when $X_1$ has deficient rank.
Choose an orthonormal eigenbasis of $\Psi^{\mathsf T}\Psi$ by the real spectral theorem~\cite[Thm.~7.29, p.~245]{Axler2024}. Write $S$ for the $3\times4$ matrix of coordinates of the columns of $X_1$ in this eigenbasis
and $\lambda_k$ for the eigenvalues. Since $0\le t\lambda_k\le1$, there are nonnegative factors $a_{r,k}$ whose squares satisfy the relation of the
hypothesis, $a_{1,k}^2=ta_{0,k}^2+(1-t)a_{2,k}^2$, given by
\[
 a_{0,k}=\sqrt{\lambda_k},\qquad a_{1,k}=1,\qquad
 a_{2,k}=\sqrt{(1-t\lambda_k)/(1-t)} .
\]
Put $Y_r=\diag(a_{r,1},a_{r,2},a_{r,3})$. Then $G_1=S^{\mathsf T}S$, and since $X_0=\Psi X_1$,
$G_0=X_1^{\mathsf T}\Psi^{\mathsf T}\Psi X_1=S^{\mathsf T}Y_0^2S$.
The relation $G_2=(G_1-tG_0)/(1-t)$ now gives $G_2=S^{\mathsf T}Y_2^2S$.
The columns of $Y_rS$ and $X_r$ therefore have equal Gram matrices. The induced isometry of their column spans extends by orthonormal completion to $O_r\in O(3)$ with $X_r=O_rY_rS$~\cite[Cor.~6.36, p.~203]{Axler2024}.

For row $S_k$ of $S$ put $w_{r,k}=a_{r,k}|S_k|/2$. These coordinates are nonnegative, and
$\sum_k w_{r,k}^2=\tr G_r/4=1$. Their squares satisfy
$w_{1,k}^2=tw_{0,k}^2+(1-t)w_{2,k}^2$. Write $\delta_r=\det O_r$.
For signs $\varepsilon_k$ of product $\delta_r\delta_s$ the map
$R=O_r\diag(\varepsilon)O_s^{\mathsf T}$ is a proper rotation, and
\[
 \sum_i X_{r,i}\cdot RX_{s,i}
 =\sum_k\varepsilon_k a_{r,k}a_{s,k}|S_k|^2
 =4\sum_k\varepsilon_k w_{r,k}w_{s,k}.
\]

Suppose no pair admits a rotation giving a sum above two. For every distinct pair the signed sum
$\sum_k\varepsilon_k w_{r,k}w_{s,k}$ is then at most $1/2$ whenever $\prod_k\varepsilon_k=\delta_r\delta_s$.
This will force all three unsigned inner products $w_r\cdot w_s$ above $1/2$, a contradiction
since two of the determinants agree and for that pair all signs may be positive.

For a fixed pair write
$d=w_r\cdot w_s$ and $\theta_k=w_{r,k}w_{s,k}$. When the determinants agree, taking all signs positive gives
$d\le1/2$. When they differ, reversing the sign at $k$ gives $d-2\theta_k\le1/2$. This last bound holds
in both cases since $\theta_k\ge0$. Adding the bounds at the two coordinates $i,j$ other than $k$
gives $(d-2\theta_i)+(d-2\theta_j)=2d-2(d-\theta_k)=2\theta_k\le1$.
Thus $\theta_k\le1/2$ for every pair and every $k$.

If $w_0=w_2$, the relation between the squares gives $w_1=w_0$ and all three inner products equal one. Otherwise
$w_0-w_2$ has both signs, since the two vectors have equal norm and nonnegative coordinates.
Among its three coordinates exactly one is positive, or exactly one is negative. The relation between the squares and the assumption on all
pairs are unchanged when $w_0,w_2$ and $t,1-t$ are exchanged, so one may assume that
$w_{0,k}>w_{2,k}$ at just one coordinate $k$. The relation between the squares puts each
coordinate of $w_1$ strictly between those of $w_0$ and $w_2$ where these are unequal. Thus $a=w_{0,k}>b=w_{1,k}>c=w_{2,k}\ge0$,
while off $k$ one has $w_{0,j}\le w_{1,j}\le w_{2,j}$, both inequalities strict for some $j$.
At this $j$ the coordinate of $w_1$ is positive. Consequently
\[
 1-b^2+bc < w_1\cdot w_2 \le \tfrac12+2bc .
\]
The lower bound uses $\sum_{j\ne k}w_{1,j}^2=1-b^2$. The upper bound uses $d-2\theta_k\le1/2$
for the pair $w_1,w_2$, with $\theta_k=bc$. Comparing the two bounds gives $b(b+c)>1/2$.
For the pair $w_0,w_1$ the bound on $\theta_k$ gives $ab\le1/2$, so $b+c>a$.

Since $a-c<b$, the comparisons off $k$ give, for $s=1,2$,
\[
 w_0\cdot w_s\ge1-a^2+a w_{s,k}\ge1-a(a-c)>1-ab\ge\tfrac12 .
\]
Also $b-c<a$, so $w_1\cdot w_2>1-b(b-c)\ge1-ab\ge1/2$. This contradicts the bound for the
pair with equal determinants.
\end{proof}

\leannote{formal}{\leandecl{exists_nonzero_area_columns}.}
\begin{numthm}{Corollary}{6}[Two columns with nonzero signed double area]\label{cor:rows:noncollinear}
Let $p^1,\dots,p^4$ be phase vectors satisfying~\eqref{eq:family}. Some two of the columns $g^{uv}$ of~\eqref{eq:columns} have nonzero signed double area.
\end{numthm}

\begin{proof}
Write $g_m\in\RR^6$ for row $m$ of $g$. If two rows $r,s$ agreed, the graph $\Gamma$ of
Lemma~\ref{lem:dep:triangle} for these rows would have six edges, exceeding the bound of four.
Distinctness is needed for the strict inequalities $0<t<1$ in Lemma~\ref{lem:gram}. For a column $h$ write
$d(h)=(h_1-h_0,h_2-h_0)$. Expanding the cyclic sum gives $\sarea(h,k)=\det(d(h),d(k))$.
If every two columns had signed double area zero,
all $2\times2$ minors of the matrix with rows $g_1-g_0$ and $g_2-g_0$ would vanish. The three
distinct rows would then lie on one line, with one in the open segment between the other two.
The Gram matrices of the vectors $\hopf(p^u_m)$, $u=1,\dots,4$, have unit diagonals and these rows give their off-diagonal
entries, so the middle Gram matrix is the same strict convex combination of the other two. Lemma~\ref{lem:gram},
with the four vectors from the middle row as columns of $X_1$, then gives $r\ne s$ and $R\in SO(3)$ with
$\sum_u\hopf(p^u_r)\cdot R\,\hopf(p^u_s)>2$, contrary to the upper bound of two in~\eqref{eq:rotation}.
\end{proof}
 \par
\section{Counting the dependent triples}\label{sec:count}

\leannote{route}{\leandecl{no_five_mutually_unbiased_bases}.
Lean counts triples for which some product of three projections has trace with zero real part (Lemma~\ref{lem:trace:dep}).}
\begin{numthm}{Theorem}{7}\label{thm:five}
There are no five pairwise mutually unbiased orthonormal bases of $\HH^3$.
\end{numthm}

\begin{proof}
Suppose five exist. Make one basis standard. By Section~\ref{sec:fifth} the other four have
ray representatives $D_{p^u}F$, giving six columns $g^{uv}$ of inner products $\hopf(p^u_m)\cdot\hopf(p^v_m)$.
By Corollary~\ref{cor:rows:noncollinear} some two columns have
nonzero signed double area. Columns sharing a label have zero area by~\eqref{eq:collinear},
so the chosen pairs are disjoint. Relabel them $12$ and $34$.

As in the proof of Corollary~\ref{cor:rows:noncollinear}, put $d(h)=(h_1-h_0,h_2-h_0)$. Since
$\sarea(h,k)=\det(d(h),d(k))$, the vectors $d(g^{12})$ and $d(g^{34})$ are independent.
Each of $13,14,23,24$ shares a label with both chosen pairs. By~\eqref{eq:collinear} its column
has difference vector proportional to both independent vectors, hence zero. These four columns
are constant.

Fix any two distinct rows. In the graph of Lemma~\ref{lem:dep:triangle}, a pair is an edge
when its column has equal entries in those rows. The four constant columns give the edges $13,14,23,24$.
These exhaust the bound of four, so neither $12$ nor $34$ can be an edge.

Fixing any one of the five bases as the standard basis therefore gives exactly four columns with a
repeated entry. The bases $I$, $D_{p^u}F$, $D_{p^v}F$ represent the rays of the fixed basis and of the
bases $u,v$ after the common change of coordinates, which preserves dependence. By
Lemma~\ref{lem:dep:rep}, column $uv$ of $g$ has a repeated entry exactly when these three bases form a dependent
triple. Hence exactly four dependent triples contain the fixed basis. Each triple is counted once at
this basis, however many choices of vectors witness dependence.
Counting over the five choices gives $5\cdot4=20$ incidences. Each dependent triple contains three
bases, and three does not divide twenty.
\end{proof}

\leannote{route}{\leandecl{maximum_four}. Lean proves existence with the four bases of $\CC^3$.}
\begin{numthm}{Corollary}{8}\label{cor:four}
Every family of pairwise mutually unbiased orthonormal bases of $\HH^3$ has at most four members, and
families of four exist.
\end{numthm}

\begin{proof}
A larger family, finite or not, contains five bases, which Theorem~\ref{thm:five} excludes. Families
of four exist: the quartets of Chterental and {\DJ}okovi\'c are examples~\cite[Ex.~5.5, p.~27]{ChterentalDokovic2008}.
\end{proof}

\begin{remark}
Dimension three enters the proof in three places: the normal form $D_p(\sqrt3F)D_\lambda$ of
quaternionic Hadamard matrices of order three in Section~\ref{sec:fifth}; the invertibility of $2$
modulo three, used for the bijection $(b,c)\mapsto(c-b,-b-c)$ behind~\eqref{eq:autocorr} and for the
exponents in Lemma~\ref{lem:dep:rep}; and the three rows of each column $g^{uv}$, which make two columns
into three points of $\RR^2$ whose collinearity is the single condition $\sarea=0$.
\end{remark}

Up to equivalence $\CC^3$ has only one family of four pairwise mutually unbiased
bases~\cite[Thm.~6.5, p.~11]{BoykinSitharamTiepWocjan2007}, \cite[\S2.2, pp.~4--5, and Table~1, p.~15]{BrierleyWeigertBengtsson2010}.
Let $D=\diag(1,\omega,\omega)$, the diagonal matrix with entries $\omega^{m^2}$. The bases $I$, $F$,
$DF$ and $D^2F$ are pairwise mutually unbiased. The entries of $D^eF$ have modulus $1/\sqrt3$
for $e=0,1,2$. For the pairs $(F,DF)$, $(F,D^2F)$ and $(DF,D^2F)$ the relative phases are
$h_m=\omega^{em^2}$ with $e=1,2,1$, respectively. Each satisfies~\eqref{eq:autocorr}, as $\beta=0$ and
$\sum_m\omega^{e((m+1)^2-m^2)}=\omega^e\sum_m\omega^{2em}=0$. These four bases, called the
\emph{complex quartet} here, form a complete set of mutually unbiased bases of $\CC^3$.

Not every family of four is equivalent to the complex quartet. The one-parameter family of
quartets of Chterental and {\DJ}okovi\'c, which they describe as ``genuine quaternionic'', consists of the quartets $I$, $F$,
$A(s,t)/\sqrt3$, $A(-s,-t)/\sqrt3$, where $A(s,t)$ has diagonal entries $\zeta=-\tfrac12+si+tj$
and off-diagonal entries $1$, and $s^2+t^2=3/4$; at $t=0$ it gives four bases of $\CC^3$~\cite[Ex.~5.5 and the sentence before it, p.~27]{ChterentalDokovic2008}.
Families are compared through the following invariant of three bases.

\begin{definition}
For orthonormal bases $U,V,W$ of $\HH^3$ with vectors $u_a$, $v_b$, $w_c$, put
\[
 \sigma(U,V,W)=6\sum_{a,b,c}\Bigl(\re\bigl((u_a^*v_b)(v_b^*w_c)(w_c^*u_a)\bigr)-\tfrac19\Bigr)^2 .
\]
\end{definition}

In~\cite[Lem.~4.7(i),(iii), p.~21]{MacGregor2026planes} $\sigma$ is called the share and written in this form.
The cyclic products of three inner products are
the $3$-products of~\cite[\S5, pp.~29--30]{Waldron2025}, and their real parts are three-point Bargmann
invariants~\cite[\S2.1, p.~5]{CohnKumarMinton2016}. For pairwise unbiased bases, moving $w_c^*u_a$ to the front inside the real part and summing over $a$ using
$\sum_au_au_a^*=I$ gives $|v_b^*w_c|^2=1/3$, so $1/9$ is the mean of the $27$ real parts, and $\sigma$ is $162=6\cdot27$ times their variance. The factor $6$
normalizes $\sigma$ to equal one on every triple of the complex quartet, as the proof of
Proposition~\ref{prop:inequiv} shows. The value of $\sigma$ is unchanged by a common unitary change of
coordinates, which preserves all inner products; by rephasing a vector, since $u_a\mapsto u_a\lambda$ replaces
the product by $\bar\lambda(\cdots)\lambda$, which has the same real part, while a phase on
$v_b$ or $w_c$ cancels inside the product; by reordering the vectors of a
basis, which permutes the $27$ terms; and by permuting $U,V,W$, since the real part of a product of
quaternions is invariant under cyclic permutation and under conjugation, which reverses the order of the
factors~\cite[\S5, p.~30]{Waldron2025}. So $\sigma$ is an invariant of the equivalence of
Chterental and {\DJ}okovi\'c~\cite[\S5, p.~21]{ChterentalDokovic2008}.

\leannote{formal}{\leandecl{oneParameterQuartet_share}, \leandecl{oneParameterQuartet_not_equivalent}.}
\begin{numthm}{Proposition}{9}\label{prop:inequiv}
For $s,t$ real with $s^2+t^2=3/4$, $\sigma\bigl(I,F,A(s,t)/\sqrt3\bigr)=1-\tfrac23t^2$. For $t\neq0$ the quartet $I$, $F$,
$A(s,t)/\sqrt3$, $A(-s,-t)/\sqrt3$ is not equivalent to the complex quartet.
\end{numthm}

\begin{proof}
Let $u_a$ be the standard basis vectors, $v_b$ the columns of $F$ and $w_c$ the columns of
$A(s,t)/\sqrt3$, and write $A=A(s,t)$. Then $u_a^*v_b=\omega^{ab}/\sqrt3$ and $w_c^*u_a=\bar A_{ac}/\sqrt3$, and
\[
 v_b^*w_c=\tfrac13\sum_m\omega^{-mb}A_{mc}
 =\tfrac13\Bigl(\sum_m\omega^{-mb}+\omega^{-cb}(\zeta-1)\Bigr),
\]
because column $c$ of $A$ is the all-ones column with $\zeta-1$ added in row $c$. The sum of
$\omega^{-mb}$ over $m$ is $3$ for $b=0$ and $0$ otherwise. The number
$x_{abc}=\re\bigl((u_a^*v_b)(v_b^*w_c)(w_c^*u_a)\bigr)$ is therefore
\[
 x_{a0c}=\tfrac19\re\bigl((2+\zeta)\bar A_{ac}\bigr),\qquad
 x_{abc}=\tfrac19\re\bigl(\omega^{(a-c)b}(\zeta-1)\bar A_{ac}\bigr)\quad(b\neq0).
\]
Here $\re\zeta=-\tfrac12$ and $|\zeta|^2=\tfrac14+s^2+t^2=1$. There are four cases.
For $b=0$ and $a\neq c$, six index triples, $x=\tfrac19\re(2+\zeta)=\tfrac16$.
For $b=0$ and $a=c$, three index triples, $x=\tfrac19(2\re\zeta+|\zeta|^2)=0$.
For $b\neq0$ and $a=c$, six index triples, $x=\tfrac19(|\zeta|^2-\re\zeta)=\tfrac16$.
For $b\neq0$ and $a\neq c$, twelve index triples, the exponent $(a-c)b$ is $1$ for six of them and $-1$ for the
other six, and with $\omega^{\pm1}=-\tfrac12\pm\tfrac{\sqrt3}2i$ and $\zeta-1=-\tfrac32+si+tj$ this gives
$x=\tfrac19\bigl(\tfrac34\mp\tfrac{\sqrt3}2s\bigr)$.

The differences $x-\tfrac19$ are $-\tfrac19$ three times, $\tfrac1{18}$ twelve times and
$-\tfrac1{36}\mp\tfrac{\sqrt3}{18}s$ six times for each sign. Their squares add up to
$\tfrac1{27}+\tfrac1{27}+\tfrac1{108}+\tfrac19s^2=\tfrac1{12}+\tfrac19s^2$, so
$\sigma=\tfrac12+\tfrac23s^2=1-\tfrac23t^2$, using $s^2=\tfrac34-t^2$.

Next, every triple of the complex quartet has $\sigma=1$. At $s=\sqrt3/2$ and $t=0$ one has $\zeta=\omega$.
Column $0$ of $A(\sqrt3/2,0)$ is $\omega$ times column $0$ of $\sqrt3D^2F$, and its columns $1$ and $2$ are
columns $2$ and $1$ of $\sqrt3D^2F$, so the two matrices give the same basis up to reordering and
rephasing. Substituting $t=0$ in $1-\tfrac23t^2$ therefore gives $\sigma(I,F,D^2F)=1$. Two unitaries permute the complex quartet,
up to reordering and rephasing the vectors of each basis. The diagonal matrix $D$ fixes the rays of $I$
and, as $D^3=I$, carries $F$, $DF$, $D^2F$ to $DF$, $D^2F$, $F$. The matrix $F^*$ carries $F$ to $I$ and $I$
to $F^*$, whose column $b$ is column $-b$ of $F$. With the Gauss sums $\sum_m\omega^{m^2}=1+2\omega=i\sqrt3$
and $\sum_m\omega^{2m^2}=-i\sqrt3$, complete the square using
$m^2+(b-a)m\equiv(m-(b-a))^2-(b-a)^2$ modulo three and the analogous identity for $2m^2$.
This gives
\[
 (F^*DF)_{ab}=\tfrac{i}{\sqrt3}\,\omega^{-(b-a)^2},\qquad (F^*D^2F)_{ab}=-\tfrac{i}{\sqrt3}\,\omega^{(b-a)^2},
\]
so, since $-(b-a)^2\equiv 2b^2+2a^2+2ab$ modulo three, column $b$ of $F^*DF$ is
$i\omega^{2b^2}$ times column $2b$ of $D^2F$, and column $b$ of $F^*D^2F$ is
$-i\omega^{b^2}$ times column $b$ of $DF$. Thus $D$ permutes the four bases by a cycle of length three
fixing $I$, and $F^*$ exchanges $I$ with $F$ and $DF$ with $D^2F$. The group they generate is
transitive on the four bases, hence on the four triples, each of which is the complement of one basis.
By the invariance of $\sigma$, every triple of the complex quartet has $\sigma=1$; for a second source
see~\cite[eq.~(5.1) and the sentence after it, p.~22]{MacGregor2026planes}.

Equivalent families have the same values of $\sigma$ on corresponding triples. For $t\neq0$ the quartet
of the proposition contains a triple with $\sigma<1$, so it is not equivalent to the complex quartet.
\end{proof}

The complex quartet admits no fifth basis in $\HH^3$ also by the argument of~\cite{MacGregor2026planes}. Each of its triples
has $\sigma=1$, and in~\cite{MacGregor2026planes} the values of $\sigma$ on the triples formed by two fixed bases and each other
member of a pairwise unbiased family add up to at most $2$, while each such value is at least
$1-1/\sqrt3$ in $\HH^3$. A fifth basis would add at least $1-1/\sqrt3$ to the two values equal to one on
the triples containing any two fixed bases of the complex quartet~\cite[Lem.~4.7(i),(iii), p.~21, eq.~(5.1) and the sentence after it, p.~22, Thm.~5.4, p.~26, and Cor.~5.5, p.~27]{MacGregor2026planes}.

In other dimensions the bound $2n+1$ is attained in $\HH^2$, by the five bases given in the introduction, and, by Kantor's construction from orthogonal spreads, for $n=4^k$ with $k\ge1$~\cite[Thm.~1.1, p.~750, Prop.~4.3, p.~760, and Thm.~6.1, p.~763]{Kantor1995}.
Cohn, Kumar and Minton list a complete set of $2n+1$ bases of $\HH^n$ among the previously known universal optima in
quaternionic projective space, marked as possibly existing only for some $n$~\cite[Table~2.3, p.~14]{CohnKumarMinton2016}. Recent work treats the reflection groups that preserve
the five bases of $\HH^2$~\cite[\S1, pp.~1--2, and \S4, pp.~11--12]{BuckleyWaldron2026},
a quartet in $\HH^6$ extending the isolated triple of mutually unbiased
bases of $\CC^6$~\cite[\S8, Prop.~8.1, p.~28]{Erlwein2026}, and quaternionic Hadamard matrices of small order~\cite[\S4.1, p.~33, and \S4.3, pp.~36--39]{BennettBrightColinotNayak2026}, \cite[Thms.~3--6]{HigginbothamWorley2022}.

Whether $\HH^3$ admits five mutually unbiased bases was also asked recently in a spectral reformulation~\cite[Thm.~1.1, p.~2, and \S6, item~2, p.~10]{Eriksson2026}.
By Corollary~\ref{cor:four} every quartet in $\HH^3$ is maximal. The classification of quartets, part of
Problem~6.3 of Chterental and {\DJ}okovi\'c, is not settled here.
 \par
\section{The Lean formalization}\label{sec:lean}
The Lean~4 theorem \leandecl{QuaternionicMUB.DimensionThree.no_five_mutually_unbiased_bases}
states Theorem~\ref{thm:five}, and \leandecl{QuaternionicMUB.DimensionThree.maximum_four} states
Corollary~\ref{cor:four}. The latter and the two definitions it uses read as follows, in the
namespace \texttt{QuaternionicMUB.\allowbreak DimensionThree} with \texttt{open scoped Matrix} and with
docstrings and the proof omitted; the Mathlib-only file \texttt{Challenge.lean} of the package states
them in the same words.
\begin{Verbatim}[fontsize=\scriptsize,fontfamily=zi4,xleftmargin=0pt]
abbrev Basis := ↥(unitary (Matrix (Fin 3) (Fin 3) (Quaternion ℝ)))

def MutuallyUnbiased (U V : Basis) : Prop :=
  ∀ a b, Quaternion.normSq ((U.valᴴ * V.val) a b) = (1 / 3 : ℝ)

theorem maximum_four :
    (∀ S : Set Basis, S.Pairwise MutuallyUnbiased → S.Finite ∧ S.ncard ≤ 4) ∧
    (∃ B : Fin 4 → Basis, Function.Injective B ∧ Pairwise (fun i j => MutuallyUnbiased (B i) (B j)))
\end{Verbatim}
A \texttt{Basis} is a $3\times3$ quaternionic unitary matrix, read as the basis of its columns, and
\texttt{MutuallyUnbiased} says that every entry of $U^*V$ has squared norm $1/3$, as in the
introduction. The first conjunct is equivalent to Theorem~\ref{thm:five}, since a pairwise unbiased set
that is infinite or has more than four elements contains five bases, and it asserts finiteness
because \texttt{Set.ncard} assigns $0$ to an infinite set; the second conjunct is the existence part of
Corollary~\ref{cor:four}.

The collinearity statement~\eqref{eq:collinear} is
\leandecl{signed_area_eq_zero_of_common_basis}, and the rotation bound~\eqref{eq:rotation}
is \leandecl{rotation_bound}. The two declarations at Lemma~\ref{lem:dep:rep}
give, respectively, the criterion for a fixed pair of rows and the equivalence
between a shared vertex for some pair of rows and a dependent triple.
Proposition~\ref{prop:inequiv} is
\leandecl{oneParameterQuartet_share} and \leandecl{oneParameterQuartet_not_equivalent}; there $\sigma$ and
the equivalence of families of four are defined from the basis matrices, and the complex quartet is the one
that witnesses Corollary~\ref{cor:four}. The formal proof of Theorem~\ref{thm:five} counts triples of bases
for which some product of three rank-one projections, one per basis, has trace with zero real part. The
following lemma connects that count with dependent triples.

\leannote{part}{\leandecl{dependent_rays_iff_zero_triple_trace}. Lean proves the last equivalence of the lemma for the three bases, by another route.}
\begin{numthm}{Lemma}{10}\label{lem:trace:dep}
Let $u,v,w$ be unit vectors taken from three pairwise mutually unbiased orthonormal bases of $\HH^3$,
one from each, and put $P_x=xx^*$. The squared distance from $w$ to the right span $u\HH+v\HH$ is
$3\re\tr(P_uP_vP_w)$. Hence $u,v,w$ are right-linearly dependent if and only if
$\re\tr(P_uP_vP_w)=0$, and some choice of one vector from each basis is right-linearly
dependent exactly when some such choice has $\re\tr(P_uP_vP_w)=0$.
\end{numthm}

\begin{proof}
For quaternionic matrices $\re\tr(XY)=\re\tr(YX)$, because $\re(xy)=\re(yx)$ for quaternions, so
$\tau=\re\tr(P_uP_vP_w)$ equals $\re\bigl((u^*v)(v^*w)(w^*u)\bigr)$. Put $a=u^*v$, $b=u^*w$ and
$c=v^*w$, each of squared norm $1/3$. The vector $e=v-ua$ is orthogonal to $u$ and
$|e|^2=1-|a|^2=\tfrac23$, so $u\HH+v\HH$ is the orthogonal sum of $u\HH$ and $e\HH$. The orthogonal
projections of $w$ onto these lines are $u(u^*w)$ and $e(e^*w)/|e|^2$, so the squared distance from $w$ to
$u\HH+v\HH$ is
\[
 1-|b|^2-\tfrac32|y|^2=\tfrac32\bigl(\tfrac49-|y|^2\bigr),\qquad y=e^*w=c-\bar ab.
\]
Expanding,
\[
 |y|^2=|c|^2+|a|^2|b|^2-2\re(\bar c\bar ab)
 =\tfrac49-2\re\bigl((w^*v)(v^*u)(u^*w)\bigr),
\]
and conjugating the last product reverses the factors without changing the real part. This gives
$(w^*u)(u^*v)(v^*w)$, a cyclic permutation of $(u^*v)(v^*w)(w^*u)$, so the real part is $\tau$.
The squared distance is therefore $3\tau$. As
$|u^*v|^2=\tfrac13<1$, the vectors $u$ and $v$ are right-linearly independent, so $u,v,w$ are dependent
exactly when $w\in u\HH+v\HH$, that is, when $\tau=0$. The last statement follows by taking one choice of
vectors at a time.
\end{proof}

The order-three normal form, the autocorrelation condition for mutual unbiasedness of $F,D_hF$ and the Bessel inequality for the
subspaces $\Pi_u$ are imported from the Lean formalization~\cite{MacGregor2026planeslean} of the author's
earlier paper~\cite{MacGregor2026planes}, and the four bases of $\CC^3$ from its dependency
\texttt{albert-\allowbreak sequential-\allowbreak measurements}~\cite{MacGregor2026sequentiallean}.
The declarations here refer to tag \texttt{v1.0.0}, commit \texttt{12f6e508}, of the
repository on the title page. The proof was checked with Lean~4.36.0~\cite{deMouraUllrich2021}
and Mathlib~\cite{Mathlib2020} at commit \texttt{fc4f59e5}, using the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound} of Lean.

\Needspace{9\baselineskip}

\Needspace{11\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFcurrent The introduction specifies suitable $a$ in dimension two and relates equal parameters to the one-parameter family of Chterental and {\DJ}okovi\'c. Section~\ref{sec:fifth} clarifies the choice of phase vectors, and Section~\ref{sec:lean} identifies the Lean revision.
Expanded the cancellation in Lemma~\ref{lem:dep:rep} and the count of dependent triples in Theorem~\ref{thm:five}.

\PFversion{1}{9 December 2026} First public version.
\par\endgroup
\end{document}